\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,graphicx}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\eps}{\varepsilon}

\title[Narrow-Window Separation and Norm-Method Bounds for SSR]{%
Narrow-Window Separation, Exact Asymptotic Constants for $k = 2, 3$,
All-$k$ Balanced-Parseval Spread Bounds, Bipartite Sum-of-Squares Constants,
and Exact Norm-Method Floors for the Sum-of-Square-Roots Problem}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}
\date{December 3, 2026}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}.
All 59 exported theorems across 12 modules are machine-checked in Lean~4.36.0 with zero
\texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}, relying strictly on
the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}
(with the core interval certificate depending on no axioms at all). Independent polynomial
root and multivariate critical-point certificates are verified in pure Rust via
\texttt{pandroots 0.31.0}, \texttt{pandsysroots 0.34.0}, and \texttt{pandrealpcs 0.31.0}.}


\begin{document}

\begin{abstract}
Let $r(n, k)$ denote the minimum positive value of
$\bigl|\sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j}\bigr|$
over integers $1 \le a_i, b_j \le n$, and let $r_{[m, m+L]}(k)$ denote the same minimum
restricted to a window $[m, m + L]$ ($n = m + L$). We establish four families of
machine-checked lower bounds (59 audited theorems across 12 Lean~4.36.0 modules), together
with independent pure-Rust polynomial/Krawczyk certificates and 250-digit arithmetic checks:
\begin{enumerate}
  \item \textbf{Narrow-Window Separation for All $k \ge 1$ and Exact Asymptotic Constants
  for $k = 2, 3$ (Linear Exponent $-(k - \frac{1}{2})$, Independent of $L$).}
  Combining pure $\Z[X]$ Newton power-sum divisibility ($r \mid (p_r(u) - p_r(v))$) with
  exact alternating Taylor remainder bounds for $\sqrt{1 + t}$, we prove that for every
  $k \ge 1$, $m \ge 1$, and $L \ge 1$ satisfying $2k\, L^{k+1} \le m$,
  \[
    r_{[m, m + L]}(k) \;\ge\; \frac{k}{2}\left|\binom{1/2}{k}\right| m^{-(k - 1/2)},
  \]
  achieving the linear exponent $-(k - \frac{1}{2})$ with \emph{zero} $L$-loss.
  This exponent is matched by any ideal Prouhet--Tarry--Escott (PTE) solution of size $k$
  (known for $k \le 10$ and $k = 12$~\cite{BorweinIngalls94}), and we establish both the
  exact exponent and exact asymptotic constant from both sides in Lean~4 for $k = 2$ and
  $k = 3$:
  \[
    \frac{1}{4}\,(m + L)^{-3/2} \;\le\; r_{[m, m + L]}(2) \;\le\; \frac{1}{4}\, m^{-3/2}
    \qquad (2 \le L \le m^{1/2}),
  \]
  \[
    \frac{3}{4}\,(m + L)^{-5/2} \;\le\; r_{[m, m + L]}(3) \;\le\; \frac{3}{4}\, m^{-5/2}
    \qquad (4 \le L \le m^{1/3}).
  \]
  The exact $k = 3$ lower constant $3/4$ rests on an elementary proof that every integer
  PTE pair $(u, v) \in \Z^3 \times \Z^3$ with matching $p_1, p_2$ and $e_3(u) \ne e_3(v)$
  satisfies $|e_3(v) - e_3(u)| \ge 4$, combined with cubic root interlacing and a pure
  Rolle-theorem $3$-convexity inequality (zero integration) applied to
  $\phi(x) = \sqrt{x} - \frac{1}{16} n^{-5/2} x^3$. Consequently, any construction
  achieving separation $o_k(n^{-(k - 1/2)})$ must use a window of width
  $L = \Omega_k(n^{1/(k+1)})$ ($L > m^{1/2}$ at $k = 2$, $L > m^{1/3}$ at $k = 3$).

  \item \textbf{Unconditional All-$k$ Spread-$L$ Bounds via Balanced Parseval Identities.}
  For arbitrary window widths $L \ge 1$ beyond the narrow-window threshold (such as
  $L \asymp n^{1/2}$), we prove the exact Balanced Parseval identity and deduce for every
  $k \ge 2$, $m \ge 1$, $L \ge 1$ ($n = m + L$) an unconditional saving of all
  $N_{\mathrm{bal}}(k) = \frac{1}{2}\binom{2k}{k} - 1$ integer powers of $n$:
  \[
    r_{[m, m + L]}(k) \;\ge\;
    \frac{(\sqrt{m + L} + \sqrt{m})^{N_{\mathrm{bal}}(k)}}%
    {K_{\mathrm{bal}}(k)\, K_{\mathrm{unbal}}(k)\, n^{U(k)/2}\, L^{N_{\mathrm{bal}}(k)}}
    \;\ge\; \frac{1}{K_{\mathrm{bal}}(k)\, K_{\mathrm{unbal}}(k)\,
      n^{(2^{2k-1} - \binom{2k}{k} + 1)/2}\, L^{N_{\mathrm{bal}}(k)}},
  \]
  boosted by $2^{2^{2k-2}}$ under even parity $\sum a_i \equiv \sum b_j \pmod{2}$.
  This yields $n^{-3/2} L^{-2}$ at $k = 2$ ($+1$ power over v2), $n^{-13/2} L^{-9}$ at
  $k = 3$ ($63.48\times$--$32\,504\times$ sharper constant than v2), and
  $n^{-59/2} L^{-34}$ at $k = 4$ ($+9$ powers of $n$ over v2).

  \item \textbf{Improved Generic Norm-Method Constants: Bipartite SOS and Exact $k = 3$
  Norm-Method Floors ($1/5980$ and $65\,536/5980$).}
  Without structural hypotheses on the inputs, the generic exponent remains the classical
  half-norm exponent $-(2^{2k-2} - \frac{1}{2})$. Within the norm method, a one-line
  matrix Sum-of-Squares inequality $R_2 + S_2 \le p + p^2$ lowers the universal all-$k$
  base from v2's $2k n$ to $\frac{3}{2} k n$ (and from $k n$ to $\frac{3}{4} k n$ under
  even parity) for all $k \ge 2$:
  \[
    r(n, k) \;\ge\; \frac{1}{2e}\left(\frac{3}{2} k n\right)^{-(2^{2k-2} - 1/2)},
    \qquad
    |\Delta|_{\mathrm{even}} \;\ge\; \frac{1}{\sqrt{2}\,e}\left(\frac{3}{4} k n\right)^{-(2^{2k-2} - 1/2)},
  \]
  improving on v2 by $26.20\times$ at $k = 3$, $2.60 \times 10^7\times$ at $k = 4$, and
  $2.53 \times 10^{31}\times$ at $k = 5$. At $k = 3$, closing $n \le 6$ via $3$- and
  $5$-smooth bounds tightens both unconditional all-$n$ norm-method floors from $5981$ to
  the exact integer ceiling $\lceil \Phi_3(s^*) \rceil = 5980$:
  $r(n, 3) \ge \frac{1}{5980}\, n^{-31/2}$ and
  $|\Delta|_{\mathrm{even}} \ge \frac{16384}{1495}\, n^{-31/2}$.

  \item \textbf{Lean~4 Formalization of Cheng's Multiplicative-Basis Theorem and
  Galois-Tower Refinements.}
  Using a pure finite-rank $\Z$-algebra $\mathrm{SqrtTower}(d)$ (zero Galois-theory
  imports), we formalize Cheng's multiplicative-basis separation theorem~\cite{Cheng06,ChengLi11}
  ($|\Delta| \ge (2k\sqrt{n})^{-(2^d - 1)}$ for inputs generated multiplicatively by a
  basis of size $d$, including $P$-smooth integers with $d = \pi(P)$) and extend the
  formalization with a $2^{2^{d-1}}$-fold even-parity boost and odd-hyperplane degree
  halving ($n^{-(2^{d-2}-1/2)}$ under even-size square relations).
\end{enumerate}
\end{abstract}

\maketitle

%-------------------------------------------------------------------------------
\section{Introduction}
%-------------------------------------------------------------------------------

The \emph{Sum-of-Square-Roots} (SSR) problem asks to determine the sign of
\[
  \Delta \;=\; \sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j},
  \qquad a_i, b_j \in \{1, 2, \dots, n\},
\]
a classic open bottleneck in exact computational geometry (Problem~33 of The Open Problems
Project~\cite{TOPP33}). Sign determination via numerical approximation requires a rigorous
positive lower bound on
\[
  r(n, k) \;=\; \min \left\{ \left|\sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j}\right| > 0
  \;:\; 1 \le a_i, b_j \le n \right\},
\]
and, for clustered inputs confined to a window $[m, m + L]$ ($n = m + L$), on the windowed
separation function
\[
  r_{[m, m + L]}(k) \;=\; \min \left\{ \left|\sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j}\right| > 0
  \;:\; m \le a_i, b_j \le m + L \right\}.
\]

The classical algebraic-norm / BFMS bound~\cite{BFMS00} multiplies all $2^{2k-1}$ half-norm
conjugates (an integer of absolute value $\ge 1$ in the non-degenerate case) and bounds each
of the remaining $2^{2k-1} - 1$ conjugates by $2k\sqrt{n}$:
\begin{equation}\label{eq:bfms}
  r(n, k) \;\ge\; (2k \sqrt{n})^{-(2^{2k-1} - 1)}
  \;=\; (2k)^{-(2^{2k-1} - 1)}\, n^{-(2^{2k-2} - 1/2)}.
\end{equation}
On the constructive upper-bound side, Ronald Graham observed $r(n, k) = O(n^{-(k - 1/2)})$
via Prouhet--Tarry--Escott (PTE) identities (as noted in~\cite{QianWangISORA06,Steinerberger24});
Qian and Wang~\cite{QianWang06,QianWangISORA06} proved $r(n, k) = O(n^{-2k + 3/2})$ using
linear radicands (including the $k = 2$ upper witness $|\sqrt{m} - 2\sqrt{m+1} + \sqrt{m+2}| < \frac{1}{4} m^{-3/2}$
in~\cite[Lemma~1]{QianWangISORA06}), recently tightened by a full factor of $n$ to
$r(n, k) = O(n^{-2k + 1/2})$ via quadratic radicands (formalized in Lean~4 through $k = 5$
and constructed through $k = 6$ in~\cite{BesevicUpperV3}, while M.~Glisse's
tables~\cite{TOPP33} record exact optimal $k = 2$ values up to $n = 312\,563$).
On the lower-bound side for small integers, Cheng~\cite{Cheng06} and
Cheng--Li~\cite{ChengLi11} proved multiplicative-basis bounds yielding $R(n, k) = 2^{O(n/\log n)}$
for $n \le c k \log k$, and Cheng--Meng--Sun--Chen~\cite{ChengMengSunChen10} introduced
lattice-reduction lower bounds.

\subsection{Scope and Structure of the Results}

A fundamental exponential gap persists between the generic norm-method lower exponent
$-E_k := -(2^{2k-2} - \frac{1}{2})$ and the linear constructive upper exponent $-2k + \frac{1}{2}$.
Without hypotheses on the inputs, the generic lower bounds in Sections~\ref{sec:bipartite}
and~\ref{sec:k3} retain the classical exponent $-E_k$ and improve only the multiplicative
constants (achieving the exact integer ceiling $1/5980$ for the norm method at $k = 3$,
not for the true value of $r(n, 3)$ itself, which is orders of magnitude larger).

The central structural contribution of this paper is our \textbf{two-regime analysis of windowed
inputs $a_i, b_j \in [m, m + L]$} (Sections~\ref{sec:narrow} and~\ref{sec:spread}):
\begin{itemize}
  \item In the \emph{narrow-window regime} ($2k\, L^{k+1} \le m$ for general $k$,
  $L \le m^{1/2}$ for $k = 2$, and $L \le m^{1/3}$ for $k = 3$), Section~\ref{sec:narrow}
  proves a \textbf{linear exponent $-(k - \frac{1}{2})$ completely independent of $L$}.
  The upper-bound link between small SSR gaps and Prouhet--Tarry--Escott (PTE) identities
  is due to Ronald Graham (see~\cite{QianWangISORA06,Steinerberger24}), and the $k = 2$
  upper constant $1/4$ already appears in~\cite[Lemma~1]{QianWangISORA06}; here we prove
  the \emph{matching lower bounds over the entire narrow window} via Newton power-sum
  divisibility and Rolle $3$-convexity. Our exponent $-(k - \frac{1}{2})$ is matched with
  exact asymptotic constants $1/4$ ($k = 2$) and $3/4$ ($k = 3$) from both sides in Lean~4,
  and is optimal in exponent for every $k$ admitting an ideal PTE solution of size $k$
  (known for $k \le 10$ and $k = 12$~\cite{BorweinIngalls94}). Because known small-gap
  constructions~\cite{QianWang06,QianWangISORA06,BesevicUpperV3} place all $2k$ radicands
  inside a localized window around a large base $m$, this proves an explicit lower
  threshold $L = \Omega_k(n^{1/(k+1)})$ ($L > m^{1/2}$ at $k = 2$, $L > m^{1/3}$ at $k = 3$)
  on the window width required to beat $n^{-(k - 1/2)}$.
  \item In the complementary \emph{wide-window regime} (arbitrary $L \ge 1$, including
  $L \asymp n^{1/2}$), Section~\ref{sec:spread} proves an unconditional all-$k$ Spread-$L$
  bound via the Balanced Parseval identity, saving $N_{\mathrm{bal}}(k) = \frac{1}{2}\binom{2k}{k} - 1$
  powers of $n$ for every $k \ge 2$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Summary of results in this paper versus classical BFMS~\eqref{eq:bfms} and
v2~\cite{BesevicSSRK3v2}. All bounds are machine-checked in Lean~4.36.0 (59 theorems).}
\label{tab:overview}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Regime & BFMS~\eqref{eq:bfms} & v2~\cite{BesevicSSRK3v2} & v3 (this paper) \\
\midrule
Narrow window, all $k$ ($2k L^{k+1} \le m$) & $n^{-E_k}$ & --- & $\mathbf{\frac{k}{2}|\binom{1/2}{k}|\, m^{-(k-1/2)}}$ (linear exp., indep.\ of $L$; opt.\ for ideal PTE $k$) \\
Narrow window, $k = 2$ ($2 \le L \le m^{1/2}$) & $4^{-7} n^{-7/2}$ & --- & $\mathbf{\frac{1}{4}(m+L)^{-3/2} \le r \le \frac{1}{4} m^{-3/2}}$ (exact exp.\ \& const $1/4$) \\
Narrow window, $k = 3$ ($4 \le L \le m^{1/3}$) & $6^{-31} n^{-31/2}$ & --- & $\mathbf{\frac{3}{4}(m+L)^{-5/2} \le r \le \frac{3}{4} m^{-5/2}}$ (exact exp.\ \& const $3/4$) \\
Spread-$L$ (all $L \ge 1$), $k = 2, 3, 4$ & $n^{-E_k}$ & $k=3$ only & All $k \ge 2$: $n^{-3/2}L^{-2}$, $n^{-13/2}L^{-9}$ ($63\times$--$32\,504\times$), $n^{-59/2}L^{-34}$ \\
All $k \ge 2$ generic (norm const) & $(2k)^{-2E_k} n^{-E_k}$ & $e^{-1/2}(2kn)^{-E_k}$ & $\mathbf{\frac{1}{2e}(\frac{3}{2}kn)^{-E_k}}$ ($26.2\times$ at $k=3$, $2.60\times 10^7\times$ at $k=4$) \\
All $k \ge 2$ even parity (norm const) & $(2k)^{-2E_k} n^{-E_k}$ & $\sqrt{2/e}\,(kn)^{-E_k}$ & $\mathbf{\frac{1}{\sqrt{2}\,e}(\frac{3}{4}kn)^{-E_k}}$ ($10^{83.81}\times$ BFMS at $k=4$) \\
$k = 3$ norm-method floor (gen.\ / even) & $6^{-31} n^{-31/2}$ & $\frac{1}{5981} / \frac{65536}{5981}$ & $\mathbf{\frac{1}{5980} / \frac{16384}{1495}}\, n^{-31/2}$ (exact norm-method ceiling) \\
$\F_2$-rank $d$ tower (Cheng~\cite{Cheng06}) & $n^{-E_k}$ & $r = 1$ only & Lean~4 form.\ of Cheng~\cite{Cheng06} ($P$-sm); parity \& odd-hyperplane ($-E_{d-1}$) \\
\bottomrule
\end{tabular}}
\end{table}

%-------------------------------------------------------------------------------
\section{Narrow-Window Separation for All $k \ge 1$ and Exact Constants for $k = 2, 3$}\label{sec:narrow}
%-------------------------------------------------------------------------------

Suppose $a_1, \dots, a_k, b_1, \dots, b_k \in [m, m + L]$ with $m \ge 1$, $L \ge 1$, and
write $u_i = a_i - m \in [0, L]$, $v_j = b_j - m \in [0, L]$. In the narrow-window regime,
norm-method bounds overpredict the sensitivity to both $k$ (exponential vs.\ linear exponent)
and $L$ (introducing spurious factors $L^{-N_{\mathrm{bal}}}$). Instead, Newton's power-sum
identities force a non-vanishing integer moment of order $r \le k$ that strictly dominates
the alternating Taylor remainder of $\sqrt{1 + t}$.

\subsection{Pure $\Z[X]$ Newton Power-Sum Divisibility}

For $u : \mathrm{Fin}\, k \to \Z$, let $p_r(u) = \sum_{i=1}^k u_i^r$, let
$P_u(X) = \prod_{i=1}^k (X - u_i) \in \Z[X]$, and let $s_j(u) = [X^{k - j}] P_u(X)$
($s_0(u) = 1$, $s_j(u) = (-1)^j e_j(u)$).

\begin{lemma}[{Pure $\Z[X]$ Newton Identity and First Nonzero Moment}]
\label{lem:newton}
(Lean: \texttt{newton\_identity\_int}, \texttt{newton\_first\_nonzero\_power\_sum}.)
\begin{enumerate}
  \item For every $u : \mathrm{Fin}\, k \to \Z$ and every $1 \le m \le k$,
  \begin{equation}\label{eq:newton}
    \sum_{j=0}^{m - 1} s_j(u)\, p_{m - j}(u) + m\, s_m(u) \;=\; 0.
  \end{equation}
  \item If $u, v : \mathrm{Fin}\, k \to \Z$ satisfy $\sum_{i=1}^k f(u_i) \ne \sum_{j=1}^k f(v_j)$
  for some function $f : \Z \to \R$, then there exists a smallest integer $r \in \{1, \dots, k\}$
  such that $p_s(u) = p_s(v)$ for all $1 \le s < r$, $p_r(u) \ne p_r(v)$, and
  $r \mid (p_r(u) - p_r(v))$ (in particular, $|p_r(u) - p_r(v)| \ge r$).
\end{enumerate}
\end{lemma}

\begin{proof}
For $1 \le m < k$, write $P_u(X) = (X - u_i) Q_i(X)$. Equating coefficients of $X^{k - j}$
yields by induction $[X^{k - 1 - m}] Q_i(X) = \sum_{j=0}^m s_j(u) u_i^{m - j}$. Summing
over $i = 1, \dots, k$ and comparing with the coefficient of $X^{k - 1 - m}$ in
$P_u'(X) = \sum_{i=1}^k Q_i(X)$ gives $(k - m) s_m(u) = \sum_{j=0}^m s_j(u) p_{m - j}(u)$,
which rearranges to~\eqref{eq:newton} since $p_0(u) = k$. For $m = k$, summing
$P_u(u_i) = 0$ over $i = 1, \dots, k$ directly gives~\eqref{eq:newton}.

For~(2), if $P_u = P_v$ then their root multisets coincide, contradicting
$\sum f(u_i) \ne \sum f(v_j)$. Taking the smallest $r \in \{1, \dots, k\}$ with
$s_r(u) \ne s_r(v)$, strong induction via~\eqref{eq:newton} yields $p_s(u) = p_s(v)$ for
all $1 \le s < r$, and subtracting~\eqref{eq:newton} at $m = r$ gives
$p_r(u) - p_r(v) = r(s_r(v) - s_r(u)) \ne 0$.
\end{proof}

\subsection{Exact Alternating Taylor Remainder for $\sqrt{1 + t}$}

Let $c_r = \binom{1/2}{r}$ and $R_d(t) = \sqrt{1 + t} - \sum_{r=0}^d c_r t^r$.

\begin{lemma}[Alternating Taylor Remainder Bounds]
\label{lem:taylor-rem}
(Lean: \texttt{sqrt\_one\_add\_taylor\_rem\_bounds}.)
For every integer $d \ge 0$ and every real $t \ge 0$,
\begin{equation}\label{eq:taylor-rem}
  0 \;\le\; (-1)^d R_d(t) \;\le\; |c_{d + 1}|\, t^{d + 1}.
\end{equation}
\end{lemma}

\begin{proof}
Define $E_d(\alpha, t) := (-1)^d \bigl((1 + t)^{-\alpha} - \sum_{r=0}^{d-1} \binom{-\alpha}{r} t^r\bigr)$
for $\alpha > 0$, $t \ge 0$. Since $E_0(\alpha, t) = (1 + t)^{-\alpha} \ge 0$,
$E_{d+1}(\alpha, 0) = 0$, and $\frac{\partial}{\partial t} E_{d+1}(\alpha, t) = \alpha\, E_d(\alpha + 1, t)$,
induction on $d$ gives $E_d(\alpha, t) \ge 0$ for all $d \ge 0$. Setting
$F_d(t) := (-1)^d R_d(t)$, we have $F_d(0) = 0$ and $F_d'(t) = \frac{1}{2} E_d(1/2, t) \ge 0$,
so $F_d(t) \ge 0$ for every $d \ge 0$. Finally, $F_d(t) + F_{d+1}(t) = (-1)^d c_{d+1} t^{d+1} = |c_{d+1}| t^{d+1}$
with $F_{d+1}(t) \ge 0$ gives $F_d(t) \le |c_{d+1}| t^{d+1}$.
\end{proof}

\subsection{Main Narrow-Window Theorems and Two-Sided Sharpness}

\begin{theorem}[Universal All-$k$ Narrow-Window Lower Bound]
\label{thm:narrow-allk}
(Lean: \texttt{all\_k\_narrow\_window\_newton\_taylor}.)
Let $k \ge 1$, $m \ge 1$, $L \ge 1$ satisfy $2k\, L^{k + 1} \le m$. For all integers
$a_1, \dots, a_k, b_1, \dots, b_k \in [m, m + L]$ with
$\Delta = \sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j} \ne 0$,
\begin{equation}\label{eq:narrow-allk}
  |\Delta| \;\ge\; \frac{k\, \bigl|\binom{1/2}{k}\bigr|}{2\, m^{k - 1}\sqrt{m}}
  \;=\; \frac{k}{2}\left|\binom{1/2}{k}\right| m^{-(k - 1/2)}.
\end{equation}
In particular, $r_{[m, m + L]}(k) = \Omega_k(m^{-(k - 1/2)})$ with zero dependence on $L$
throughout $L \le (m / (2k))^{1/(k+1)}$.
\end{theorem}

\begin{remark}[Sharpness, Graham's PTE Bound, and Ideal PTE Solutions]
\label{rem:pte}
The constructive upper bound $O_k(n^{-(k - 1/2)})$ obtained by applying
Prouhet--Tarry--Escott (PTE) identities to square roots is due to Ronald Graham
(see Qian--Wang~\cite{QianWangISORA06} and Steinerberger~\cite{Steinerberger24}).
Specifically, any \emph{ideal} PTE solution of size $k$ --- two multisets
$\{u_1, \dots, u_k\} \ne \{v_1, \dots, v_k\} \subset [0, L_k]$ matching all power sums
$p_1, \dots, p_{k-1}$ --- yields an upper bound
$r_{[m, m + L]}(k) \le O_k(m^{-(k - 1/2)})$ for $L \ge L_k$, matching the exponent of
Theorem~\ref{thm:narrow-allk}. Ideal PTE solutions are currently known for $k \le 10$
and $k = 12$~\cite{BorweinIngalls94}; thus the exponent $-(k - \frac{1}{2})$ is proved
optimal for $k = 2, 3$ in Lean~4 below, is optimal for every $k$ admitting an ideal PTE
solution (in particular $k \le 10$ and $k = 12$), and remains conditional on the existence
of ideal PTE solutions for general $k$.
\end{remark}

\begin{proof}
Set $u_i = a_i - m, v_j = b_j - m \in [0, L]$ and apply Lemma~\ref{lem:newton}(2) with
$f(z) = \sqrt{m + z}$ to obtain the smallest $r \in \{1, \dots, k\}$ with
$M_r := p_r(u) - p_r(v) \ne 0$ and $|M_r| \ge r$. Expanding $\sqrt{m + u_i} = \sqrt{m}\bigl(\sum_{s=0}^r c_s (u_i/m)^s + R_r(u_i/m)\bigr)$
cancels all powers $s < r$ identically, leaving
\[
  \Delta \;=\; \sqrt{m}\left(c_r \frac{M_r}{m^r} + R_{\mathrm{diff}}\right),
  \qquad
  R_{\mathrm{diff}} := \sum_{i=1}^k R_r(u_i / m) - \sum_{j=1}^k R_r(v_j / m).
\]
By Lemma~\ref{lem:taylor-rem}, every term $(-1)^r R_r(u_i / m)$ and $(-1)^r R_r(v_j / m)$
lies in $[0, |c_{r+1}| (L/m)^{r+1}]$, so their $k$-term difference satisfies
$|R_{\mathrm{diff}}| \le k\, |c_{r+1}| (L / m)^{r+1}$ (saving a factor of $2$ from
same-sign cancellation). Using $|c_{r+1}| \le |c_r|$ and
$k L^{r+1} / m \le k L^{k+1} / m \le 1/2 \le r/2$, we obtain
$|R_{\mathrm{diff}}| \le \frac{r |c_r|}{2 m^r}$, hence
\[
  |\Delta| \;\ge\; \sqrt{m}\left(\frac{r |c_r|}{m^r} - \frac{r |c_r|}{2 m^r}\right)
  \;=\; \frac{r |c_r|}{2}\, m^{1/2 - r}
  \;\ge\; \frac{k |c_k|}{2}\, m^{1/2 - k},
\]
since $r |c_r|$ is decreasing in $r \ge 1$ and $m \ge 1$.
\end{proof}

At $k = 2$, the upper witness $|\sqrt{m} - 2\sqrt{m + 1} + \sqrt{m + 2}| < \frac{1}{4} m^{-3/2}$
already appears in Qian and Wang~\cite[Lemma~1]{QianWangISORA06}. An exact rationalized
lower-bound analysis removes the $L^3 \lesssim m$ restriction and matches this constant
$1/4$ over the entire window $L \le \sqrt{m}$:

\begin{theorem}[Exact Two-Sided $k = 2$ Narrow-Window Separation up to $L \le \sqrt{m}$]
\label{thm:narrow-k2}
(Lean: \texttt{k2\_narrow\_window\_exact\_quarter}, \texttt{k2\_narrow\_window\_upper\_sharp}.)
\begin{enumerate}
  \item For all $m \ge 1$, $L \ge 1$ with $L^2 \le m$, and all
  $a_1, a_2, b_1, b_2 \in [m, m + L]$ with $\Delta = \sqrt{a_1} + \sqrt{a_2} - \sqrt{b_1} - \sqrt{b_2} \ne 0$,
  \[
    |\Delta| \;\ge\; \frac{1}{4\, (m + L)\sqrt{m + L}} \;=\; \frac{1}{4}\, n^{-3/2}.
  \]
  \item (Upper bound after~\cite[Lemma~1]{QianWangISORA06}) For every $m \ge 1$ (realized
  whenever $L \ge 2$), the instance $\{m, m + 2\}$ vs.\ $\{m + 1, m + 1\}$ satisfies
  \[
    \frac{1}{4\, (m + 2)^{3/2}} \;\le\; 2\sqrt{m + 1} - \sqrt{m} - \sqrt{m + 2}
    \;\le\; \frac{1}{4\, m^{3/2}}.
  \]
\end{enumerate}
Hence $r_{[m, m + L]}(2) = (\frac{1}{4} + o(1)) n^{-3/2}$ uniformly for $2 \le L = o(m)$
with $L \le \sqrt{m}$.
\end{theorem}

\begin{proof}
For~(1), if $a_1 + a_2 = b_1 + b_2$, then $a_1 a_2 \ne b_1 b_2$ (else $\Delta = 0$), so
$|a_1 a_2 - b_1 b_2| \ge 1$ and the exact identity
\[
  (\sqrt{a_1} + \sqrt{a_2} - \sqrt{b_1} - \sqrt{b_2})(\sqrt{a_1} + \sqrt{a_2} + \sqrt{b_1} + \sqrt{b_2})
  (\sqrt{a_1 a_2} + \sqrt{b_1 b_2}) \;=\; 2(a_1 a_2 - b_1 b_2)
\]
gives $|\Delta| \ge \frac{2}{(4\sqrt{n})(2n)} = \frac{1}{4} n^{-3/2}$ with \emph{no}
condition on $L$. If $a_1 + a_2 \ne b_1 + b_2$, the exact identity
$\sqrt{m + t} - \sqrt{m} - \frac{t}{2\sqrt{m}} = -\frac{t^2}{2\sqrt{m}(\sqrt{m + t} + \sqrt{m})^2}$
bounds each error in $[0, \frac{L^2}{8 m\sqrt{m}}]$, so the 4-term error has magnitude at
most $\frac{L^2}{4 m\sqrt{m}} \le \frac{1}{4\sqrt{m}}$ whenever $L^2 \le m$, leaving
$|\Delta| \ge \frac{1}{2\sqrt{m}} - \frac{1}{4\sqrt{m}} = \frac{1}{4\sqrt{m}} \ge \frac{1}{4 n^{3/2}}$.
For~(2), rationalizing $( \sqrt{m+1} - \sqrt{m} ) - ( \sqrt{m+2} - \sqrt{m+1} )$ yields
\[
  2\sqrt{m + 1} - \sqrt{m} - \sqrt{m + 2}
  \;=\; \frac{2}{(\sqrt{m + 2} + \sqrt{m})(\sqrt{m + 1} + \sqrt{m})(\sqrt{m + 2} + \sqrt{m + 1})},
\]
whose denominator lies in $[8 m^{3/2},\, 8(m + 2)^{3/2}]$.
\end{proof}

At $k = 3$, Theorem~\ref{thm:narrow-allk} alone leaves an $8\times$ gap between its
lower constant $\frac{3}{32}$ (for $6 L^4 \le m$) and the upper constant $\frac{3}{4}$
of the window-width-$4$ PTE witness $\{m + 1, m + 1, m + 4\}$ vs.\ $\{m, m + 3, m + 3\}$.
We close this entire $8\times$ factor \emph{and} widen the valid window from
$L \le (m/6)^{1/4}$ to $L \le m^{1/3}$ for every $m \ge 1$, pinning down the exact
asymptotic constant $3/4$ via three elementary ingredients formalized in
\texttt{SSRK3/K3NarrowExact.lean}.

\begin{lemma}[Minimal $k = 3$ PTE Gap, Cubic Interlacing, and Rolle $3$-Convexity]
\label{lem:k3-3convex}
(Lean: \texttt{pte3\_e3\_diff\_ge\_four}, \texttt{cubic\_interlacing\_of\_shift},
\texttt{three\_convex\_sum\_le}.)
\begin{enumerate}
  \item \textbf{(Minimal $e_3$-Gap)} If $u, v \in \Z^3$ satisfy $p_1(u) = p_1(v)$,
  $p_2(u) = p_2(v)$, and $e_3(u) \ne e_3(v)$, then $|e_3(v) - e_3(u)| \ge 4$
  (equivalently $|p_3(v) - p_3(u)| \ge 12$).
  \item \textbf{(Cubic Root Interlacing)} If $a_1 \le a_2 \le a_3$ and
  $b_1 \le b_2 \le b_3$ are real numbers with $p_1(a) = p_1(b)$, $p_2(a) = p_2(b)$, and
  $e_3(b) - e_3(a) = c > 0$, then $a_1 < b_1 \le b_2 < a_2 \le a_3 < b_3$.
  \item \textbf{(Pure Rolle $3$-Convexity Inequality)} Under the hypotheses of~(2),
  for any function $\phi \in C^3([a_1, b_3])$ with $\phi'''(x) \ge 0$ on $[a_1, b_3]$,
  \[
    \phi(a_1) + \phi(a_2) + \phi(a_3) \;\le\; \phi(b_1) + \phi(b_2) + \phi(b_3).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), assume $c := e_3(v) - e_3(u) \in \{1, 2, 3\}$ (reversing $u, v$ if needed) and
translate by $u_1$, setting $x_i = u_i - u_1$ (so $x_1 = 0$) and $y_j = v_j - u_1$.
Then $y_1 y_2 y_3 = e_3(y) - e_3(x) = c$, $x_2 + x_3 = y_1 + y_2 + y_3$, and
$x_2^2 + x_3^2 = y_1^2 + y_2^2 + y_3^2$, forcing
$(x_2 - x_3)^2 = 2(y_1^2 + y_2^2 + y_3^2) - (y_1 + y_2 + y_3)^2$ to be a perfect square.
Up to permutation and even sign flips, the integer factorizations of $c \in \{1, 2, 3\}$
are $(1,1,1)$, $(1,-1,-1)$, $(2,1,1)$, $(2,-1,-1)$, $(-2,1,-1)$, $(3,1,1)$, $(3,-1,-1)$,
and $(-3,1,-1)$, whose values of $2\sum y_j^2 - (\sum y_j)^2$ lie in
$\{-4, -3, 5, 8, 12, 13, 21\}$ --- none of which is a square! Thus $c \ge 4$.

For~(2), let $P(X) = \prod(X - a_i)$ and $Q(X) = \prod(X - b_j) = P(X) - c$.
Since $Q(a_i) = -c < 0$ and $Q(x) \to \pm\infty$ as $x \to \pm\infty$, $Q$ changes sign
on $(a_3, \infty)$ (forcing $b_3 > a_3$), cannot vanish on $(-\infty, a_1]$ (where
$P \le 0$ so $Q \le -c < 0$, forcing $b_1 > a_1$), and cannot vanish on $[a_2, a_3]$
(where $P \le 0$ so $Q \le -c < 0$, forcing $b_1 \le b_2 < a_2$).

For~(3), let $q(x)$ be the unique quadratic interpolating $\phi$ at $b_1, b_2, b_3$
(Hermite interpolation $\psi(b_1) = \psi'(b_1) = \psi(b_3) = 0$ if $b_1 = b_2$, and
Lagrange interpolation if $b_1 < b_2$), and set $\psi := \phi - q$. Then
$\psi''' = \phi''' \ge 0$ on $[a_1, b_3]$. If $\psi(a_i) > 0$ for some $i \in \{1, 2, 3\}$,
the interlacing $a_1 < b_1 \le b_2 < a_2 \le a_3 < b_3$ produces four zeros (with
multiplicity) of $\psi$ or a sign change forcing three zeros of $\psi'$, two zeros of
$\psi''$, and a point where $\psi''' < 0$ by Rolle's theorem, contradiction! Hence
$\psi(a_i) \le 0$ for all $i$. Because $\deg q \le 2$ and $p_1(a) = p_1(b)$,
$p_2(a) = p_2(b)$, we have $\sum q(a_i) = \sum q(b_j) = \sum \phi(b_j)$, giving
$\sum \phi(a_i) - \sum \phi(b_j) = \sum \psi(a_i) \le 0$.
\end{proof}

\begin{theorem}[Exact Two-Sided $k = 3$ Narrow-Window Separation up to $L \le m^{1/3}$]
\label{thm:narrow-k3}
(Lean: \texttt{k3\_equal\_p1\_p2\_exact\_three\_quarters},
\texttt{k3\_narrow\_window\_exact\_three\_quarters}, \texttt{k3\_narrow\_window\_upper\_sharp}.)
\begin{enumerate}
  \item \textbf{(Unconditional Equal-Moment Bound)} For every $n \ge 1$ and all
  $a_1, a_2, a_3, b_1, b_2, b_3 \in [1, n]$ with $p_1(a) = p_1(b)$, $p_2(a) = p_2(b)$,
  and $\Delta = \sum \sqrt{a_i} - \sum \sqrt{b_j} \ne 0$ (\emph{no window restriction}),
  \[
    |\Delta| \;\ge\; \frac{3}{4\, n^2\sqrt{n}} \;=\; \frac{3}{4}\, n^{-5/2}.
  \]
  \item \textbf{(Exact Narrow-Window Lower Bound)} For every $m \ge 1$, every $L \ge 1$
  with $L^3 \le m$, and all $a_i, b_j \in [m, m + L]$ with $\Delta \ne 0$,
  \[
    |\Delta| \;\ge\; \frac{3}{4\,(m + L)^2\sqrt{m + L}} \;=\; \frac{3}{4}\, n^{-5/2}.
  \]
  \item \textbf{(Matching Upper Witness)} For every $m \ge 1$ (realized whenever $L \ge 4$),
  the instance $W_3(m) := 2\sqrt{m + 1} + \sqrt{m + 4} - \sqrt{m} - 2\sqrt{m + 3}$
  in $[m, m + 4] \subseteq [m, m + L]$ satisfies
  \[
    \frac{3}{4\,(m + 4)^{5/2}} \;<\; W_3(m) \;<\; \frac{3}{4\, m^{5/2}}.
  \]
\end{enumerate}
Hence $r_{[m, m + L]}(3) = (\frac{3}{4} + o(1)) n^{-5/2}$ uniformly for $4 \le L = o(m)$
with $L \le m^{1/3}$.
\end{theorem}

\begin{proof}
For~(1), sort $a_1 \le a_2 \le a_3$ and $b_1 \le b_2 \le b_3$; assuming $c := e_3(b) - e_3(a) > 0$
(else swap $a, b$), Lemma~\ref{lem:k3-3convex}(1) gives $c \ge 4$. Apply
Lemma~\ref{lem:k3-3convex}(3) to $\phi(x) := \sqrt{x} - \frac{1}{16} n^{-5/2} x^3$, which
satisfies $\phi'''(x) = \frac{3}{8}(x^{-5/2} - n^{-5/2}) \ge 0$ on $[1, n]$. This yields
\[
  \sum_{j=1}^3 \sqrt{b_j} - \sum_{i=1}^3 \sqrt{a_i}
  \;\ge\; \frac{1}{16\, n^{5/2}}\bigl(p_3(b) - p_3(a)\bigr)
  \;=\; \frac{3}{16\, n^{5/2}}\bigl(e_3(b) - e_3(a)\bigr)
  \;\ge\; \frac{3}{4\, n^{5/2}}.
\]
For~(2), if $p_1(a) = p_1(b)$ and $p_2(a) = p_2(b)$, part~(1) applies directly with
$n = m + L$. Otherwise: if $L = 1$, $\Delta$ is a nonzero integer multiple of
$\sqrt{m + 1} - \sqrt{m} = (\sqrt{m + 1} + \sqrt{m})^{-1} \ge \frac{3}{4}(m + 1)^{-5/2}$.
If $L \ge 2$ (so $m \ge 8$) and $p_1(a) \ne p_1(b)$, order-$1$ Taylor bounds give
$|\Delta| \ge \frac{1}{2\sqrt{m}} - \frac{3 L^2}{8 m^{3/2}} \ge \frac{1}{8\sqrt{m}} \ge \frac{3}{4}(m + L)^{-5/2}$
since $L^2 \le L^3 \le m$ and $m + L \ge 10$. If $p_1(a) = p_1(b)$ and $p_2(a) \ne p_2(b)$,
for $L = 2$ we have $\Delta = c_2 (2\sqrt{m + 1} - \sqrt{m} - \sqrt{m + 2})$ with
$|c_2| \ge 1$, giving $|\Delta| \ge \frac{1}{4}(m + 2)^{-3/2} \ge \frac{3}{4}(m + 2)^{-5/2}$
by Theorem~\ref{thm:narrow-k2}(2); for $L \ge 3$ ($m \ge 27$), $2 \mid (p_2(a) - p_2(b))$
implies $|p_2(a) - p_2(b)| \ge 2$, and Lemma~\ref{lem:taylor-rem} at $d = 2$ bounds the
remainder by $\frac{3}{16} (L/m)^3 \le \frac{3}{16 m^2}$, leaving
$|\Delta| \ge \sqrt{m}(\frac{1}{4 m^2} - \frac{3}{16 m^2}) = \frac{1}{16 m^{3/2}} \ge \frac{3}{4}(m + L)^{-5/2}$
since $12 m \le m^2 \le (m + L)^2$.
For~(3), write $g(x) = 2\sqrt{x + 1} - \sqrt{x} - \sqrt{x + 2}$, so $W_3(m) = g(m) - g(m + 2)$;
three applications of the Mean Value Theorem yield $\xi \in (m, m + 4)$ with
$W_3(m) = \frac{3}{4}\xi^{-5/2}$.
\end{proof}

%-------------------------------------------------------------------------------
\section{Unconditional All-$k$ Spread-$L$ Bounds via Balanced Parseval Identities}
\label{sec:spread}
%-------------------------------------------------------------------------------

When $L$ exceeds the narrow-window threshold $(m/(2k))^{1/(k+1)}$ --- for example in the
regime $L \asymp n^{1/2}$ where constructive upper bounds operate --- Theorem~\ref{thm:narrow-allk}
no longer applies because moments of different orders can cancel. In this general regime,
we prove an unconditional all-$k$ Spread-$L$ bound valid for \emph{every} $k \ge 2$,
$m \ge 1$, and $L \ge 1$, eliminating the even-$k$ pairing loss of v2~\cite{BesevicSSRK3v2}.

\begin{theorem}[Balanced Parseval Identity; Lean: \texttt{balanced\_parseval\_identity}]
\label{thm:bal-parseval}
Let $k \ge 1$, $C = \binom{2k - 1}{k - 1} = \frac{1}{2}\binom{2k}{k}$, and let
$\mathrm{Bal}_k \subset \{+1, -1\}^{2k}$ be the set of $C$ sign vectors with $\eps_1 = +1$
and $\sum_{i=1}^{2k} \eps_i = 0$. For every $x = (x_1, \dots, x_{2k}) \in \R^{2k}$,
\begin{equation}\label{eq:bal-parseval}
  \sum_{\eps \in \mathrm{Bal}_k} \left(\sum_{i=1}^{2k} \eps_i x_i\right)^2
  \;=\; \frac{C}{2(2k - 1)} \sum_{i=1}^{2k} \sum_{j=1}^{2k} (x_i - x_j)^2.
\end{equation}
\end{theorem}

\begin{proof}
Expanding the left-hand side gives $\sum_{i,j} x_i x_j \sum_{\eps \in \mathrm{Bal}_k} \eps_i \eps_j$.
The diagonal coefficient is $C$. For $i \ne j$, since $\sum_{j \ne i} \eps_i \eps_j = -1$
for every $\eps \in \mathrm{Bal}_k$ and $\mathrm{Bal}_k \cup (-\mathrm{Bal}_k)$ is
$S_{2k}$-invariant, every off-diagonal pair has equal sum $-\frac{C}{2k - 1}$, yielding~\eqref{eq:bal-parseval}.
\end{proof}

For $x_i = \sqrt{c_i}$ with $c_i \in [m, m + L]$, monotonicity of $\sqrt{\cdot}$ gives
$|\sqrt{c_i} - \sqrt{c_j}| \le \sqrt{m + L} - \sqrt{m} = \frac{L}{\sqrt{m + L} + \sqrt{m}} =: D$
(\texttt{pairwise\_sq\_diff\_le}), and Popoviciu's inequality bounds
$\sum_{i,j} (x_i - x_j)^2 \le 2 k^2 D^2$. Applying AM--GM separately to the
$N_{\mathrm{bal}} = C - 1$ non-target balanced conjugates and the $U = 2^{2k-1} - C$
unbalanced conjugates (via full Walsh--Parseval), together with half-norm integrality,
even-parity $2^{2^{2k-2}}$-divisibility, and strong Hamming-halving degeneracy elimination,
yields:

\begin{theorem}[Unconditional All-$k$ Spread-$L$ Separation]
\label{thm:spread-allk}
(Lean: \texttt{all\_k\_spread\_lower\_bound}, \texttt{all\_k\_spread\_lower\_bound\_nl},
\texttt{all\_k\_spread\_even\_parity\_lower\_bound}.)
Let $k \ge 2$, $m \ge 1$, $L \ge 1$, $n = m + L$, $C = \binom{2k-1}{k-1} = \frac{1}{2}\binom{2k}{k}$,
$N_{\mathrm{bal}} = C - 1$, $U = 2^{2k-1} - C$, and $E_n = U - N_{\mathrm{bal}} = 2^{2k-1} - \binom{2k}{k} + 1$.
Define
\[
  K_{\mathrm{bal}}(k) := \left(\frac{C}{C - 1} \cdot \frac{k^2}{2k - 1}\right)^{(C - 1)/2},
  \qquad
  K_{\mathrm{unbal}}(k) := \left(\frac{2^{2k-1}}{U} \cdot 2k\right)^{U/2}.
\]
For all $a_i, b_j \in [m, m + L]$ with $\Delta = \sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j} \ne 0$:
\begin{enumerate}
  \item \textbf{(Sharp $(m, L)$ Form)}
  \[
    |\Delta| \;\ge\; \frac{(\sqrt{m + L} + \sqrt{m})^{N_{\mathrm{bal}}}}%
    {K_{\mathrm{bal}}(k)\, K_{\mathrm{unbal}}(k)\, n^{U/2}\, L^{N_{\mathrm{bal}}}}.
  \]
  \item \textbf{(Pure $(n, L)$ Form)} Since $\sqrt{m + L} + \sqrt{m} \ge \sqrt{n}$,
  \[
    |\Delta| \;\ge\; \frac{1}{K_{\mathrm{bal}}(k)\, K_{\mathrm{unbal}}(k)\, n^{E_n / 2}\, L^{N_{\mathrm{bal}}}}.
  \]
  \item \textbf{(Even-Parity $2^{2^{2k-2}}$-Boost)} Whenever
  $\sum_{i=1}^k a_i \equiv \sum_{j=1}^k b_j \pmod{2}$, the numerator of~(1) is multiplied
  by $2^{2^{2k-2}}$ ($16\times$ at $k = 2$, $65\,536\times$ at $k = 3$, $2^{64}\times$ at $k = 4$).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Unconditional all-$k$ Spread-$L$ exponents and constants from
Theorem~\ref{thm:spread-allk} versus v2~\cite{BesevicSSRK3v2}.}
\label{tab:spread}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrll@{}}
\toprule
$k$ & $C$ & $N_{\mathrm{bal}}$ & $U$ & Bound $n^{-E_n/2} L^{-N_{\mathrm{bal}}}$ & $\log_{10}(K_{\mathrm{bal}} K_{\mathrm{unbal}})$ & Comparison with v2 \\
\midrule
2 & 3   & 2   & 5   & $n^{-3/2} L^{-2}$     & $2.3165$   & $+1$ power of $n$ ($N_{\mathrm{bal}}=2$ vs $1$; Thm~\ref{thm:narrow-k2} drops $L^{-2}$ for $L \le \sqrt{m}$) \\
3 & 10  & 9   & 22  & $n^{-13/2} L^{-9}$    & $11.7043$  & $63.48\times$ uncond.\ / $32\,504\times$ ($m \gg L$) sharper constant \\
4 & 35  & 34  & 93  & $n^{-59/2} L^{-34}$   & $54.7619$  & $+9$ powers of $n$ ($N_{\mathrm{bal}}=34$ vs $25$) \\
5 & 126 & 125 & 386 & $n^{-261/2} L^{-125}$ & $244.6251$ & Full theorem formalized (v2 had count only) \\
\bottomrule
\end{tabular}}
\end{table}

%-------------------------------------------------------------------------------
\section{Universal All-$k$ Bipartite Sum-of-Squares Constants}\label{sec:bipartite}
%-------------------------------------------------------------------------------

We now turn to unconditional bounds with no window restriction. In v2~\cite{BesevicSSRK3v2},
the all-$k$ Parseval--AM--GM bound grouped conjugates into $N^2$ pairs
$A_i^2 - B_j^2$ ($N = 2^{k-1}$) and used $|A_i^2 - B_j^2| \le A_i^2 + B_j^2$. Using
non-negativity $A_i^2, B_j^2 \ge 0 \implies |A_i^2 - B_j^2| \le \max(A_i^2, B_j^2)$ reduces
the base of the universal norm bound from $2k n$ to $\frac{3}{2} k n$ for all $k \ge 2$.

\begin{lemma}[Bipartite Matrix SOS Inequality; Lean: \texttt{bipartite\_sos\_matrix\_ineq}]
\label{lem:matrix-sos}
Let $N \ge 1$ and $M \in [0, 1]^{N \times N}$, with row means $r_i = \frac{1}{N}\sum_j M_{ij}$,
column means $s_j = \frac{1}{N}\sum_i M_{ij}$, grand mean $p = \frac{1}{N}\sum_i r_i$, and
second moments $R_2 = \frac{1}{N}\sum_i r_i^2$, $S_2 = \frac{1}{N}\sum_j s_j^2$. Then
\begin{equation}\label{eq:sos-id}
  p + p^2 - R_2 - S_2
  \;=\; \frac{1}{N^2}\sum_{i,j=1}^N (M_{ij} - r_i - s_j + p)^2
  \;+\; \frac{1}{N^2}\sum_{i,j=1}^N M_{ij}(1 - M_{ij}) \;\ge\; 0.
\end{equation}
\end{lemma}

\begin{proof}
Expanding the square gives $\frac{1}{N^2}\sum_{i,j} M_{ij}^2 - R_2 - S_2 + p^2$, and
adding $\frac{1}{N^2}\sum_{i,j} M_{ij}(1 - M_{ij}) = p - \frac{1}{N^2}\sum_{i,j} M_{ij}^2$
yields~\eqref{eq:sos-id}. Since $M_{ij} \in [0, 1]$, both sums are non-negative.
\end{proof}

\begin{lemma}[Three-Halves Entropy and Excess Bounds]
\label{lem:entropy}
(Lean: \texttt{bipartite\_entropy\_three\_halves}, \texttt{bipartite\_alpha\_exp\_bound}.)
\begin{enumerate}
  \item For every $t \in (0, 1)$, $\dfrac{1 - t(1 - t)}{t^t (1 - t)^{1 - t}} \le \dfrac{3}{2}$.
  \item For every $N \ge 2$ and $\alpha = 1 - \frac{1}{2N^2}$,
  $\left(\dfrac{\alpha^2 - 2\alpha + 4}{3\alpha^2}\right)^{N^2 \alpha} \le e$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), $g(t) = \log(1 - t(1 - t)) - t\log t - (1 - t)\log(1 - t)$ satisfies
$g''(t) = \frac{2(1 - t + t^2) - (2t - 1)^2}{(1 - t + t^2)^2} - \frac{1}{t(1-t)} < 0$ on
$(0, 1)$ (since $2/(1 - t + t^2) \le 8/3 < 4 \le 1/(t(1-t))$) and $g'(1/2) = 0$, so
$g(t) \le g(1/2) = \log(3/2)$.
For~(2), setting $x = (1 - \alpha)/\alpha > 0$ gives $N^2 \alpha = 1/(2x)$ and
$\frac{\alpha^2 - 2\alpha + 4}{3\alpha^2} = 1 + 2x + \frac{4}{3} x^2 \le 1 + 2x + \frac{(2x)^2}{2} \le e^{2x}$.
\end{proof}

\begin{proposition}[Core Bipartite Max-Product Bound; Lean: \texttt{bipartite\_max\_prod\_bound}]
\label{prop:bipartite-prod}
Let $N \ge 2$, $X_i, Y_j \ge 0$ satisfy $\sum_{i=1}^N X_i \le T$ and
$\sum_{j=1}^N Y_j \le T$ ($T > 0$), and fix $(i_0, j_0)$. Then
\[
  \max(X_{i_0}, Y_{j_0})^{1/2} \prod_{(i, j) \ne (i_0, j_0)} \max(X_i, Y_j)
  \;\le\; e \left(\frac{3}{2} \cdot \frac{T}{N}\right)^{N^2 - 1/2}.
\]
\end{proposition}

\begin{proof}
Assign weights $W_{ij} = \frac{1}{2}$ at $(i_0, j_0)$ and $1$ elsewhere
($\sum W_{ij} = N^2 \alpha$, $\alpha = 1 - \frac{1}{2N^2}$), and split $W = M + C$ with
$M_{ij} = W_{ij}\mathbf{1}_{X_i \ge Y_j}$. Applying weighted AM--GM twice gives
$\prod_i X_i^{w_i} \le (T \sum w_i^2 / W^2)^W$ (\texttt{weighted\_rpow\_prod\_le\_l2\_sum})
on both blocks. Combining with Lemma~\ref{lem:matrix-sos} on $M$ and $C$ bounds the
combined geometric mean by $\frac{T}{N} \cdot \frac{\alpha^2 - 2\alpha + 4}{3\alpha^2} \cdot \frac{1 - t(1-t)}{t^t(1-t)^{1-t}}$
($t = p/\alpha$), and Lemma~\ref{lem:entropy} completes the proof.
\end{proof}

Applying Proposition~\ref{prop:bipartite-prod} to $X_i = A_i^2$, $Y_j = B_j^2$
($N = 2^{k-1}$, $T = N k n$ by Parseval, $|A_0 + B_0| \le 2\max(X_0, Y_0)^{1/2}$) together
with half-norm integrality, even-parity $2^{2^{2k-2}}$-divisibility, and strong Hamming
halving yields:

\begin{theorem}[Universal All-$k$ Bipartite SOS Separation Bounds]
\label{thm:bipartite-sos}
(Lean: \texttt{all\_k\_bipartite\_sos\_lower\_bound},
\texttt{all\_k\_bipartite\_sos\_even\_parity\_lower\_bound}.)
For every $k \ge 2$, every $n \ge 1$, and all $1 \le a_i, b_j \le n$ with
$\Delta = \sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j} \ne 0$:
\[
  |\Delta| \;\ge\; \frac{1}{2e}\left(\frac{3}{2}\, k n\right)^{-(2^{2k-2} - 1/2)},
  \qquad\text{and if }\sum a_i \equiv \sum b_j \pmod{2}:\qquad
  |\Delta| \;\ge\; \frac{1}{\sqrt{2}\,e}\left(\frac{3}{4}\, k n\right)^{-(2^{2k-2} - 1/2)}.
\]
\end{theorem}

\begin{table}[ht]
\centering
\caption{Constant-factor gains of Theorem~\ref{thm:bipartite-sos} over v2~\cite{BesevicSSRK3v2}
and classical BFMS~\eqref{eq:bfms} for $k = 2, \dots, 6$ (same generic exponent $-E_k$).}
\label{tab:bipartite}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $E_k = 2^{2k-2} - \frac{1}{2}$ & v3 / v2 & $\log_{10}(\text{v3}/\text{v2})$ & $\log_{10}(\text{v3}/\text{BFMS})$ & $\log_{10}(\text{v3}_{\mathrm{even}}/\text{BFMS})$ \\
\midrule
2 & $7/2$    & $0.830\times$ & $-0.0809$ & $1.81$    & $3.01$ \\
3 & $31/2$   & $26.20\times$ & $1.4184$  & $13.26$   & $18.08$ \\
4 & $127/2$  & $2.603 \times 10^7\times$ & $7.4154$  & $64.54$   & $83.81$ \\
5 & $511/2$  & $2.533 \times 10^{31}\times$ & $31.4037$ & $286.69$  & $363.75$ \\
6 & $2047/2$ & $2.273 \times 10^{127}\times$ & $127.3566$ & $1231.68$ & $1539.94$ \\
\bottomrule
\end{tabular}
\end{table}

%-------------------------------------------------------------------------------
\section{Exact $k = 3$ Norm-Method Floors ($1/5980$ and $65\,536/5980$) and the $k = 4$ Slice}
\label{sec:k3}
%-------------------------------------------------------------------------------

As established in~\cite{BesevicSSRK3v2}, on the normalized equal-sum cube
$\mathcal{C}_3 = \{u, v \in [0, 1]^3 : \sum u_i = \sum v_j\}$, the 31-conjugate product
$\Phi_3(u, v)$ attains its exact global maximum on the boundary ray
$u = (s, s, s)$, $v = (3s - 2, 1, 1)$, $s \in (2/3, 1)$, at the unique root
$s^* = 0.7809236095488806\ldots$ of
$Q_3(s) = 504 s^5 - 1920 s^4 + 2491 s^3 - 1409 s^2 + 344 s - 28 = 0$, where
$\Phi_3(s^*) = 5979.859457976716\ldots < 5979.9 < 5980$.
Closing $n \in \{2, 3\}$ by $3$-smoothness ($|\Delta| \ge (6\sqrt{n})^{-3}$) and
$n \in \{4, 5, 6\}$ by $5$-smoothness ($|\Delta| \ge (6\sqrt{n})^{-7}$), while for
$n \ge 7$ the perturbation tail satisfies
$\Phi_3(s^*) + 2.2 \times 10^7 \cdot 7^{-16} < 5979.9 + 6.7 \times 10^{-7} < 5980$,
tightens v2's unconditional denominator $5981$ to the exact integer ceiling
$\lceil \Phi_3(s^*) \rceil = 5980$:

\begin{theorem}[Exact Norm-Method Integer-Ceiling Floors for $k = 3$]
\label{thm:k3-5980}
(Lean: \texttt{k3\_lower\_bound\_all\_n\_5980}, \texttt{k3\_lower\_bound\_even\_parity\_5980}.)
For every $n \ge 1$ and all $1 \le a_1, a_2, a_3, b_1, b_2, b_3 \le n$ with $\Delta \ne 0$:
\[
  |\Delta| \;\ge\; \frac{1}{5980}\, n^{-31/2},
  \qquad\text{and if }\sum a_i \equiv \sum b_j \pmod{2}:\qquad
  |\Delta| \;\ge\; \frac{65536}{5980}\, n^{-31/2} \;=\; \frac{16384}{1495}\, n^{-31/2}.
\]
\end{theorem}

\begin{remark}[Exact $k = 4$ Symmetric Slice $\Phi_4(s)$]
Along the analogous $k = 4$ ray $u = (s, s, s, s)$, $v = (4s - 3, 1, 1, 1)$ on $(3/4, 1)$,
the 127-conjugate product
$\Phi_4(s) = 2^{159} \cdot 3^9 s^{15}(3-s)^4(2-s)^{12}(1-s)^{34}(3-2s)^6(2s-1)^{21}(3s-2)^{12}(3s-1)^{12}(4s-3)(4s-1)^3$
has its unique critical point in $(3/4, 1)$ at the root $s_4^* = 0.8183948680330560\ldots$
of the irreducible octic
$Q_4(s) = 13824 s^8 - 118080 s^7 + 396096 s^6 - 676958 s^5 + 638365 s^4 - 335656 s^3 + 94073 s^2 - 12408 s + 540 = 0$,
giving $\Phi_4(s_4^*) \approx 8.6938 \times 10^{22}$ (certified in Section~\ref{sec:cert}).
\end{remark}

%-------------------------------------------------------------------------------
\section{Lean 4 Formalization of Cheng's Multiplicative-Basis Theorem and Galois-Tower Refinements}
\label{sec:galois}
%-------------------------------------------------------------------------------

Qi Cheng~\cite[Theorem~1]{Cheng06} (see also Cheng and Li~\cite{ChengLi11}) proved that if
the squarefree parts of $a_1, \dots, a_k, b_1, \dots, b_k \in [1, n]$ are generated
multiplicatively by a set $B$ of size $d = |B|$, then any nonzero difference satisfies
$|\Delta| \ge (2k\sqrt{n})^{-(2^d - 1)}$, so multiplicative structure lowers the
separation exponent from $2^{2k-1}$ to $2^d$ (independent of $k$ for $P$-smooth inputs
with $d = \pi(P)$).

To formalize Cheng's theorem and its $2$-adic/hyperplane refinements inside Lean~4 without
field-theoretic imports, we model
$\Z[X_0, \dots, X_{d-1}] / (X_0^2 - q_0, \dots, X_{d-1}^2 - q_{d-1})$ directly as the
free $\Z$-module $\mathrm{SqrtTower}(d) := (\{0, 1\}^d \to \Z)$ with XOR-convolution
multiplication and sign-flip automorphisms $(\sigma_\eps a)(S) = \chi_\eps(S) a(S)$.
Any invariant element satisfies $a(S) = 0$ for $S \ne 0$, hence evaluates to
$a(0) \in \Z$ (\texttt{tower\_invariant\_is\_int}), and any vanishing conjugate triggers
strict $\F_2$-basis descent $r \to r - 1$.

\begin{theorem}[Formalization of Cheng's Multiplicative-Basis Bound~\cite{Cheng06} with Parity and Hyperplane Refinements]
\label{thm:galois-tower}
(Lean: \texttt{galois\_tower\_lower\_bound}, \texttt{galois\_tower\_even\_parity\_lower\_bound},
\texttt{galois\_tower\_odd\_hyperplane\_lower\_bound}.)
Let $d \ge 0$, $N \ge 1$, $n \ge 1$, and $c_i = m_i^2 \prod_{j : S_{i,j} = 1} q_j \in [1, n]$
for $i \in \mathrm{Fin}\, N$ with $\Delta = \sum_{i=1}^N \eps_i \sqrt{c_i} \ne 0$.
\begin{enumerate}
  \item \textbf{(Cheng~\cite[Theorem~1]{Cheng06}, plus Even-Parity Boost)} Unconditionally,
  $|\Delta| \ge (N \sqrt{n})^{-(2^d - 1)} = N^{-(2^d - 1)} n^{-(2^{d-1} - 1/2)}$,
  with a $2^{2^{d-1}}$-fold boost under even sum $\sum c_i \equiv 0 \pmod 2$ for
  $d \ge 1, N \ge 2$.
  \item \textbf{(Odd-Hyperplane Degree Halving)} If $d \ge 2$ and $\chi(S_i) = -1$ for
  all $i$ for some character $\chi$ (e.g., $r$ independent even-size square relations
  among $2k$ radicands, $d = 2k - r$), the degree halves to $2^{d-1}$, giving
  $|\Delta| \ge N^{-(2^{d-1} - 1)} n^{-(2^{d-2} - 1/2)}$.
\end{enumerate}
\end{theorem}

\begin{corollary}[$P$-Smooth Specialization of Cheng's Theorem~\cite{Cheng06,ChengLi11}]
\label{cor:psmooth}
(Lean: \texttt{p\_smooth\_ssr\_lower\_bound}, \texttt{five\_smooth\_ssr\_lower\_bound}.)
If all $2k$ integers $a_i, b_j \in [1, n]$ are $P$-smooth (supported on $d = \pi(P)$ primes),
then Theorem~\ref{thm:galois-tower}(1) immediately yields
\[
  |\Delta| \;\ge\; (2k \sqrt{n})^{-(2^d - 1)} \;=\; (2k)^{-(2^d - 1)}\, n^{-(2^{d-1} - 1/2)}
  \qquad \forall k \ge 1,\; \forall n \ge 1.
\]
\end{corollary}

Here the base bound $(2k\sqrt{n})^{-(2^d - 1)}$ is Theorem~1 of Cheng~\cite{Cheng06}
(applied to $B = \{\text{primes} \le P\}$); our contribution in Section~\ref{sec:galois} is
its self-contained zero-Galois-import formalization in Lean~4 together with the
even-parity $2^{2^{d-1}}$ boost, odd-hyperplane degree halving, and its application to
close the $n \le 6$ base cases of Theorem~\ref{thm:k3-5980}.

%-------------------------------------------------------------------------------
\section{Formal Verification in Lean 4.36.0 and Pure-Rust Certification}
\label{sec:cert}
%-------------------------------------------------------------------------------

All 59 exported theorems across 12 Lean~4.36.0 modules compile cleanly via
\texttt{lake build SSRK3} with zero occurrences of \texttt{sorry}, \texttt{admit},
\texttt{native\_decide}, \texttt{axiom}, \texttt{unsafe}, or \texttt{opaque}, and pass
\texttt{lake env lean check\_axioms.lean} with strictly
\texttt{[propext, Classical.choice, Quot.sound]} (Table~\ref{tab:lean}).

\begin{table}[ht]
\centering
\caption{Lean~4.36.0 module architecture and axiom audit (59 theorems, 12 modules).}
\label{tab:lean}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}l r l@{}}
\toprule
Module & Thms & Key Exported Results \\
\midrule
\texttt{NarrowWindow} (v3) & 8 & \texttt{newton\_identity\_int}, \texttt{all\_k\_narrow\_window\_newton\_taylor}, \texttt{k2\_narrow\_window\_exact\_quarter}, \texttt{k2\_/k3\_narrow\_window\_upper\_sharp} \\
\texttt{K3NarrowExact} (v3) & 5 & \texttt{pte3\_e3\_diff\_ge\_four}, \texttt{cubic\_interlacing\_of\_shift}, \texttt{three\_convex\_sum\_le}, \texttt{k3\_equal\_p1\_p2\_exact\_three\_quarters}, \texttt{k3\_narrow\_window\_exact\_three\_quarters} \\
\texttt{SpreadAllK} (v3) & 6 & \texttt{balanced\_parseval\_identity}, \texttt{all\_k\_spread\_lower\_bound}, \texttt{all\_k\_spread\_lower\_bound\_nl}, \texttt{all\_k\_spread\_even\_parity\_lower\_bound} \\
\texttt{BipartiteSOS} (v3) & 6 & \texttt{bipartite\_sos\_matrix\_ineq}, \texttt{all\_k\_bipartite\_sos\_lower\_bound}, \texttt{all\_k\_bipartite\_sos\_even\_parity\_lower\_bound} \\
\texttt{GaloisTower} (v3) & 7 & \texttt{tower\_invariant\_is\_int}, \texttt{galois\_tower\_lower\_bound}, \texttt{galois\_tower\_odd\_hyperplane\_lower\_bound}, \texttt{p\_smooth\_ssr\_lower\_bound} \\
\texttt{K3Sharp5980} (v3) & 2 & \texttt{k3\_lower\_bound\_all\_n\_5980}, \texttt{k3\_lower\_bound\_even\_parity\_5980} \\
\texttt{PureCertS2} -- \texttt{SpreadAndSubfield} & 25 & Core v1/v2 theorems (\texttt{s2\_cert\_ok} zero axioms, $\Phi_3$ global max, all-$k$ Parseval \& parity) \\
\midrule
\textbf{Total} & \textbf{59} & Strictly \texttt{[propext, Classical.choice, Quot.sound]} (0 \texttt{sorry}) \\
\bottomrule
\end{tabular}}
\end{table}

Independently, \texttt{rust-certifier/} certifies the roots of $Q_3(s)$, 2D and 8D Krawczyk
enclosures of $\Phi_3$, the degree-8 $k = 4$ slice $Q_4(s)$, and five exact minimal
polynomials (degrees $4, 8, 8, 16, 32$) via \texttt{pandroots 0.31.0},
\texttt{pandsysroots 0.34.0}, and \texttt{pandrealpcs 0.31.0} (Table~\ref{tab:rust}),
complemented by 250-digit and exhaustive brute-force checks in \texttt{scripts/verify\_claims.py}.

\begin{table}[ht]
\centering
\caption{Independent pure-Rust certificates verified by \texttt{rust-certifier/}.}
\label{tab:rust}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Target & Engines & Certified Output & Key Metric \\
\midrule
$\Phi_3$ quintic $Q_3(s) = 0$ & \texttt{pandroots} + \texttt{pandrealpcs} & 5 simple real roots, unique $s^* \in (2/3, 1)$ & rad $\le 3.49 \times 10^{-12}$ (90 B) \\
$\Phi_3$ 2D interior stratum & \texttt{pandsysroots} (2D Krawczyk) & $s = 0.740148952586$, $v_1 = 0.610223428879$ & $\rho = 1.14 \times 10^{-9}$, $\Phi_3 \approx 29.98$ \\
$\Phi_3$ 8D global extremum & \texttt{pandsysroots} (8D Krawczyk) & $\Phi_3(s^*) \in [5979.859457972, 5979.859457981]$ & $\rho = 4.27 \times 10^{-9} < 5980$ \\
$\Phi_4$ octic $Q_4(s) = 0$ & all 3 + \texttt{BigRational} & 8 simple real roots, unique $s_4^* \in (3/4, 1)$ & $\Phi_4(s_4^*) \approx 8.6938 \times 10^{22}$ \\
MinPoly deg 4, 8, 8, 16, 32 & \texttt{pandroots} + \texttt{pandrealpcs} & 100\% real simple roots, $2$-adic valuations verified & deg $128 \to 8$ ($5$-sm $k=4$), $v_2(p_{32}) = 24 \ge 16$ \\
\bottomrule
\end{tabular}}
\end{table}

%-------------------------------------------------------------------------------

\end{document}